\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,booktabs,array}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage{xcolor,hyperref}
\definecolor{ink}{HTML}{174E70}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,
 pdftitle={Vanishing of K4k(Z) through degree 104 from Alpöge's Step 17},
 pdfauthor={Leo Pintar},pdfdisplaydoctitle=true}
\selectfont
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\num}{\operatorname{num}}
\newcommand{\scl}{https://github.com/CocoSgt/riemann-hypothesis-lean/blob/7cbf7a0c32fca1badf05931879a37c3f8a2b03b4/src/Development/AutomorphicArithmetic/AutomorphicVarieties/SmallClassNumbers}
\newcommand{\kt}{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/blob/edb183a9af46cb9568e0d3caf2248e98b491e6fb/raw/research_returns/KTOWER_checkpoint_11_20261122T0001Z_unzipped/KTOWER.tex}

\begin{document}
\begin{center}
{\LARGE\bfseries Vanishing of \(K_{4k}(\Z)\) through degree 104\\[3pt]from Alpöge's Step 17\par}
\vspace{7pt}
{\large Leo Pintar}\\[2pt]
École Polytechnique\\[2pt]
Version 5, 23 November 2026
\end{center}
\begin{abstract}
Assuming the arithmetic construction in Alpöge's Step~17, we prove that \(K_{4k}(\Z)=0\) for \(1\le k\le26\). We identify the rational strict Selmer group detected by Step~17 and use the Grothendieck--Montpellier joint representation theorem and Bernoulli criterion to reduce vanishing to integral Hecke tests. In degree 104 the Bernoulli criterion selects four large primes for the second auxiliary field. Two rank-324 determinants exclude all other large primes in the first field. A rank-2,925 determinant is a unit at all four in the second. The accompanying certificates cover every lower multiple of four.
\end{abstract}
\section{The theorem and the two auxiliary fields}
Alpöge asks in Step~17, footnote~6 of his \emph{Remark}~\cite{alpoge} about the consequences of the intermediate Selmer estimate for the higher algebraic \(K\)-groups of the integers. For the degrees divisible by four the groups are finite, so the problem is to exclude each possible prime divisor of their orders. We use \(K_n\) for Quillen's algebraic \(K\)-group and \(e=2k\), so that the degree in question is \(2e=4k\).
\par\medskip
\noindent\textbf{Theorem.} \emph{Assume the arithmetic construction underlying \texttt{corGK\_of} in Alpöge's development at commit \texttt{7cbf7a0}, with the inputs supplied by \texttt{corGK}. Then}
\[
             K_{4k}(\Z)=0 \qquad (1\leq k\leq 26).
\]
The Grothendieck--Montpellier archive proves two consequences of this construction that we use and reports finite certificates through degree~80 at the cited checkpoint~\cite{ktower}. First, a nonzero strict Selmer group supplies a single representation whose traces can be tested at several places. Second, three Bernoulli units force that representation into a specified rank-three class. Our calculation uses conjugation to pass to smaller matrices and gives the prime exclusions through degree~104.

To see why two fields help, fix a hypothetical large prime divisor \(\ell\). The Selmer group that would detect it lives over \(\Q\). We can therefore choose either \(\Q(\sqrt{-3})\) or \(\Q(\sqrt{-7})\) to produce the trace tests. We choose the field in which the Bernoulli criterion holds at \(\ell\). A witness in that field would make the determinant of a particular matrix divisible by \(\ell\). Computing a determinant coprime to the candidate modulus excludes every prime divisor of that modulus at once. The proof below establishes this divisibility before using the computed values.

\paragraph{Which primes require Step 17?}
For \(\ell=2\), the known 2-primary computation applies in every degree
under consideration. For odd \(\ell<2^{31}\), the published cyclotomic
class-group computation applies. The use of Step~17 begins at \(\ell\ge2^{31}\).
Even there, individual pairs of degrees and primes can be checked directly
by cyclotomic methods. We give two such checks in degree~104. This
separates the dependence of the full theorem on Step~17 from assertions
about individual primes that one can verify independently.
\newpage

\section{From a strict Selmer class to one representation}
\label{sec:selmer}
Fix an even integer \(2\le e\le52\) and a prime \(\ell\ge2^{31}\).
Write \(G_F=\operatorname{Gal}(\overline{\Q}/F)\), let
\(\omega\) be the mod-\(\ell\) cyclotomic character, and put
\(D=(\Q_\ell/\Z_\ell)(-e)\).
For each finite prime \(q\) choose a decomposition group \(G_q\)
and its inertia group \(I_q\). The rational strict Selmer group used here is
\[
 S_e=\ker\!\left(H^1(\Q,D)\longrightarrow
 \prod_{q\ {\rm finite}}H^1(I_q,D)\ \times\
 H^1(G_2,D)\ \times\ H^1(G_\ell,D)\right).
\]
The auxiliary field \(E_d=\Q(\sqrt{-d})\), \(d=3,7\), will enter only
when we apply Step~17.

\paragraph{Identifying the length.}
Specialize Alpöge's construction to level \(N=2\), the trivial
Dirichlet character, and the coefficient ring \(\Z_\ell\) in
\(\overline{\Q}_\ell\). The coefficient module is
\(\Z_\ell\otimes_{\Z_\ell}(\Q_\ell/\Z_\ell)\) with cyclotomic action
of exponent \(-e\), hence is \(D\). In the pinned development,
\href{\scl/ClassNumberThree.lean\#L13-L30}{\texttt{vlen\_one}}
identifies \(\mathrm{Vlen}\) with the length for this twist over \(\Q\).
The cocycle criterion
\href{\scl/LenEqZeroIff.lean\#L9-L63}{\texttt{len\_eq\_zero\_iff}}
says that the length is zero precisely when every cocycle that is a
coboundary on each \(I_q\) and on both \(G_2,G_\ell\) is a global
coboundary. Each local group has its own coboundary witness.
Thus \(\mathrm{Vlen}=0\) if and only if \(S_e=0\), for either \(E_d\).

Suppose \(K_{2e}(\Z)/\ell\ne0\). By \cite[Thm.~5.1]{jkpsz}, the
\(\omega^{-e}\)-component of the class group of \(L=\Q(\zeta_\ell)\)
modulo \(\ell\) is nonzero. An equivariant quotient onto \(D[\ell]\)
gives an unramified class over \(L\) by class field theory.
The unique prime above \(\ell\) is principal, so its Frobenius in
this quotient is trivial. Since \([L:\Q]=\ell-1\), inflation--restriction
descends the class to \(\Q\) and preserves its local triviality at \(\ell\).
At every other finite prime the extension \(L/\Q\) is unramified.
As \(0<e<\ell-1\), we have \(D^{G_\Q}=0\), so the exact sequence for
multiplication by \(\ell\) injects the descended class into \(H^1(\Q,D)\).
At \(2\) the unramified group is \(D/(2^{-e}-1)D=0\), since the nonzero
scalar acts surjectively on the divisible module \(D\).
We have proved \(K_{2e}(\Z)/\ell\ne0\Rightarrow S_e\ne0\).

\paragraph{One representation at all tested places.}
Both fields satisfy the eligibility conditions of Step~17.
The Minkowski bound \(2\sqrt d/\pi<2\) gives class number one.
The discriminant \(-d\) is prime to \(2\ell\), and ramification at \(d\)
implies \(E_d\not\subset L\). This gives the kernel condition for the
trivial character. Its order, square and parity satisfy the character
conditions since \(e\) is even. Finally \(0<2e<\ell-1\), and the
coefficient ramification index is one.

Apply \cite[K17-S17-JOINT]{ktower} with the nine inputs assembled inside
\href{\scl/CorGKOf.lean\#L10-L27}{\texttt{corGK\_of}} and supplied
by \texttt{corGK} in \cite{alpoge}. If the deformation model had no
admissible points, its upper bound at the identity would have an empty
covering set, making its finite length zero. The comparison of lengths
would force \(\mathrm{Vlen}=0\). Positive length therefore supplies a
point \(f\). Its integral representation has diagonal residual characters
\(\omega^e,1,\omega^{-e}\) on \(G_{E_d}\). In particular, at the
coefficient prime \(\lambda\) determined by this point,
\[
  \tr\rho_f(g)\equiv 1+\omega(g)^e+\omega(g)^{-e}\pmod{\lambda}
  \qquad(g\in G_{E_d}).
\]
Thus all tests in one field concern a single system of Hecke eigenvalues.
The common eigenvector allows us to add its two Hecke eigenvalues. Separate witnesses at the two places would give no such identity. The construction can supply a different point in the other field. The nine input terms and their source declarations are listed in \href{\kt\#L154-L218}{the Montpellier checkpoint}.

\newpage
\section{Choosing the field and identifying the Hecke operators}
\label{sec:field-operators}
For \(\eta_d=\chi_{-d}\) set \(b_{n,d}=|\num(B_{n,\eta_d}/n)|\)
in lowest terms and \(A_d(e)=b_{e+1,d}b_{2e+1,d}\).
The three units in \cite[ES.5]{ktower} have different roles.
\(B_{1,\eta_d}\) gives the class-number condition,
\(B_{1,\eta_d\omega^{2e}}\) excludes the rank-two source type, and
\(B_{1,\eta_d\omega^e}\) excludes a self-dual rank-three source.
Under the first unit, essential self-duality of an actual source would
give self-duality. Thus a surviving point in this field gives a cuspidal
rank-three representation which is not essentially self-dual.
Here the Bernoulli numbers use the Teichmüller lift of \(\omega\).
The first value is \(-1/3\) or \(-1\), and the other two are congruent
modulo \(\ell\) to \(B_{a+1,\eta_d}/(a+1)\) for \(a=2e,e\),
respectively \cite[FV.3]{ktower}. The certificate checks that all these rational denominators are smaller than \(2^{31}\). Consequently any field with
\(\ell\nmid A_d(e)\) satisfies all three conditions. We use \(E_3\)
when \(\ell\nmid A_3(e)\) and \(E_7\) otherwise. The numerical
checks below verify the required units in the second case.

\paragraph{The full lattice stabilizer.}
At level two the allowed inertial characters factor through the
action on \(\mu_2\subset\Q\), which is trivial. Applying the \href{https://github.com/CocoSgt/riemann-hypothesis-lean/blob/7cbf7a0c32fca1badf05931879a37c3f8a2b03b4/src/Development/AutomorphicArithmetic/AutomorphicVarieties/ModularityArgument/ThresholdArguments/DenseThresholdCases/KeepLevel.lean\#L30-L36}{level theorem} to \(\rho_f\chi_\ell^{-1}\) with modulus one gives a
regular algebraic conjugate-self-dual cuspidal representation \(\Pi\)
of \(\mathrm{GL}_3/E_d\), spherical at every finite place.
Its infinitesimal parameter is \((e,0,-e)\). Its central character is
unramified at finite places and trivial at infinity, hence trivial
by class number one \cite[compact transfer]{ktower}.

Use the definite unitary group of the standard ternary Hermitian lattice.
It is a pure inner form, quasi-split at finite places. The infinity
characters \((z/\bar z)^e,1,(z/\bar z)^{-e}\) have positive conjugate
parity, as required for untwisted stable base change in odd rank.
The simple generic parameter of \(\Pi\) has trivial reduced component group. The global
multiplicity formula therefore allows the compact member at infinity,
of highest weight \((e-1,0,1-e)\), and the spherical members at split
and unramified inert places \cite[Ch.~5]{kmsw}.
At the ramified prime \(d\), let \(J_d\) be the full lattice stabilizer.
Conjugate self-duality and determinant one give unramified roots
\(z,1,z^{-1}\) for \(\Pi_w\), unitary by \cite[Cor.~1.3]{shin}.
On the diagonal torus \((E_d)_w^\times\times U(1)\), the unramified
character with uniformizer value \(z\) on the first factor and trivial on
the second has precisely these stable base-change roots. The constituents
of its normalized principal series belong to the corresponding tempered
packet \cite[\S4.7]{kmsw}. For the ramified principal series the stable base change and its reducible cases are described in \cite[\S4.4, Props.~6.1 and 7.1]{adler}. The inducing character and Borel modulus are
trivial on \(B\cap J_d\). The induced function supported on \(BJ_d\)
with value one at the identity is therefore \(J_d\)-fixed. Exactness of
compact invariants in characteristic zero gives a fixed vector in a
constituent, including when roots coincide. This is the level used by
the neighbor matrices.

\paragraph{Two trace normalizations.}
At geometric Frobenius of norm \(Q\), the twist \(\chi_\ell^{-1}\)
and the algebraic Satake normalization each multiply by \(Q\).
Thus \(\tr\rho_f\) is the sum of the unitary Satake roots.
Set \(u_Q=Q^{2e}+Q^e+1\). At split \(p\) the unweighted neighbor
operator \(H_w\) has eigenvalue \(p\sum_i z_i\), with the inverse
roots in the opposite direction. Each scaled operator \(p^{e-1}H_w\)
and \(p^{e-1}H_{\bar w}\) has residual eigenvalue \(u_p\).
At inert \(2\) in \(E_3\) the residue norm is \(4\). Relative to an
end of the unitary tree, the 18 distance-two neighbors consist of one
toward the end, one at the original height, and sixteen away.
The normalized Satake coefficients at the two extreme heights are both
\(\sqrt{16}=4\). Hence the unweighted operator \(H\) has eigenvalue
\(4z+1+4z^{-1}\), whereas base change has roots \(z,1,z^{-1}\)
\cite[Thm.~4.1]{minguez}. Its trace on the eigenline is \((H+3I)/4\),
so \(4^{e-1}(H+3I)\) has residual eigenvalue \(u_4\).

\newpage
\section{Degree 104}
\label{sec:degree104}

Set \(e=52\) and let \(\ell\ge 2^{31}\) be prime. A nonzero
strict Selmer group would force a determinant to vanish modulo \(\ell\) in
one of the two fields. The Bernoulli numbers determine which field to use.
Put
\[
\begin{split}
 p_1&=43\,279\,339\,111,\qquad p_2=490\,440\,141\,803,\\
 p_3&=63\,421\,406\,191\,963\,401\,438\,831\,238\,997,\qquad
 p_4=b_{105,3}/2162.
\end{split}
\]
The certificate proves primality of the four integers. Exact arithmetic gives
\[
 b_{53,3}=2p_1p_2p_3,\qquad b_{105,3}=2\cdot23\cdot47\,p_4,
 \qquad \gcd(b_{53,3}b_{105,3},b_{53,7}b_{105,7})=4.
\]
Thus the unit criterion applies over \(E_3\) at every large prime outside
\(M=p_1p_2p_3p_4\), and over \(E_7\) at each prime dividing \(M\).

\subsection{Why the negative eigenspace sees the witness}
Let \(v\) be a compact Hecke eigenvector belonging to the representation
\(\Pi\) supplied in the selected field. Conjugation of the field, together
with the exchange of the two sets of coefficient variables, induces a
linear involution \(J\) on the space of forms. It fixes the standard lattice
class. Over \(E_7\) it also fixes the other class, since there are exactly
two. The choice of identification of a class with its conjugate has no
effect on vectors invariant under its stabilizer.

The eigenvector \(Jv\) belongs to the conjugate system \(\Pi^c\).
Conjugate self-duality gives \(\Pi^c\simeq\Pi^\vee\). Equality with \(\Pi\)
would make the attached Galois representation self-dual by Frobenius
compatibility and Chebotarev, contrary to the Bernoulli criterion.
Strong multiplicity one distinguishes the two systems at a finite
unramified place. Thus \(v-Jv\) is nonzero in characteristic zero. An
operator commuting with \(J\) has the same eigenvalue on \(v-Jv\) as on
\(v\), provided \(v\) is its eigenvector. This applies to an inert neighbor
operator and to the sum of the two directions at a split prime.

\subsection{The two first-field determinants}
In the single lattice class over \(E_3\), counting the invariant polynomial
basis in bidegree \((51,51)\) gives dimension 657 and trace 9 for \(J\).
The negative eigenspace has dimension \((657-9)/2=324\). Write
\(u_Q=1+Q^{52}+Q^{104}\). For the inert neighbor operator \(H\) at 2 and
the two directed operators at 7, the shifted matrices on that space are
\[
 X=4^{51}(H+3I)-u_4 I,\qquad
 Z=7^{51}(H_w+H_{\bar w})-2u_7 I .
\]
The shift at 2 uses residue norm 4 and trace \((H+3I)/4\). At 7 each
direction has scaled target \(u_7\) at the same coefficient prime.
The eigenvalue of each shifted operator on \(v-Jv\) therefore reduces to
zero. Each characteristic polynomial is integral at \(\ell\). Evaluating it
at its characteristic-zero eigenvalue and reducing shows that its constant
term vanishes modulo \(\ell\), even when a chosen integral representative
of \(v-Jv\) reduces to zero.

The exact integer determinants give
\[
 \gcd(\det X,\det Z)=3^{1578}5^{33}11^{31}19^{18}23^6\cdot29\cdot79
                      \cdot p_1p_2p_3 .
\]
This excludes every large \(\ell\nmid M\). At \(p_4\) the determinant gcd is a unit, but \(p_4\mid b_{105,3}\). The unit criterion that put the hypothetical witness in the negative eigenspace over \(E_3\) therefore fails. All four primes therefore go to the second field.

There is an independent check at the first two primes. For the \emph{ordinary}
Bernoulli numbers the residues of \(B_{p_i-53}\) modulo \(p_i\) are
\(14\,311\,957\,058\) for \(i=1\) and \(449\,277\,795\,842\) for \(i=2\).
Each nonzero residue already excludes its prime from \(K_{104}(\Z)\) by the
cyclotomic argument below. The second-field computation tests all four.

\subsection{One second-field determinant}
Over \(E_7\), the prime 2 splits. Write the scaled sum
\(2^{51}(H_w+H_{\bar w})\) in the standard and nonstandard lattice
classes as \(\left(\begin{smallmatrix}A&B\\D&0\end{smallmatrix}\right)\).
The zero block expresses the fact that all seven neighbors of the
nonstandard class in each direction return to the standard class
\cite[\S3]{loeffler}. Each class has its own negative eigenspace.
Write \(v-Jv=(x,y)\) in these two spaces. Its eigenvalue \(s\) satisfies
\(s\equiv t=2u_2\pmod\lambda\), where \(\lambda\) is the common
coefficient prime above \(\ell\). Since \(\gcd(t,M)=1\), we have \(s\ne0\).
The equations \(Ax+By=sx\) and \(Dx=sy\) imply \(x\ne0\) and
\[
 (s^2I-sA-BD)x=0 .
\]
Put \(L(T)=T^2I-TA-BD\) on the standard negative space and
\(F(T)=\det L(T)\). The dimension of that space is \(\binom{27}{3}=2925\). One way
to obtain this rank is to take, for \(j=51,50\), the cube-rotation
invariants of \(\bigwedge^2\operatorname{Sym}^j(\Q^3)\).
Subtracting their dimensions imposes the incidence relation \(x\cdot y=0\)
on the two polynomial variables. For \(j=2k-1,2k-2\), twice the exterior-square character
difference on the identity, half-turns, quarter-turns and third-turns is,
respectively, \(2k(4k^2-1),-2k,2k,0\).
Weighting by the class sizes \(1,9,6,8\) and dividing by \(2\cdot24\) gives \(\binom{k+1}{3}\);
here \(k=26\).

The scaled neighbor maps preserve local coefficient lattices away from 2.
The polynomial lattice modulo the incidence relation is torsion-free
by division by its monic leading term. Taking stabilizer invariants and
applying \((I-J)/2\) gives local lattices for the operators above, so
\(F\) is integral at each candidate prime. Hence \(F(s)=0\) implies
\(F(t)\equiv0\pmod\lambda\).

The calculation evaluates a basis of integral polynomials at integral
incidence pairs. If \(V\) is their evaluation matrix and \(W\) evaluates
their images under \(L(t)\), then \(W=V[L(t)]\) in this basis.
Consequently \(\det W=\det V\,F(t)\), with \(\det V\) integral. The
divisibility \(\ell\mid\det W\) follows even if \(V\) becomes singular
after reduction. In the signed polynomial basis, each column is obtained by substituting neighbor representatives in its basis polynomial. The term \(BD\) sums two-step paths through the other lattice class. Both same-direction and opposite-direction paths enter because the operator is a sum of directions. Pairing each directed contribution with its conjugate gives an integral field trace; evaluating at the chosen incidence pairs produces the entries of \(W\). The certificate constructs \(W\) modulo the 602-bit
integer \(M\) and computes its determinant over the four prime fields.
For example the first two residues are \(32\,189\,186\,543\) and
\(445\,745\,447\,561\), respectively. The four residues give
\(\gcd(\det W,M)=1\), a contradiction in each case. This finishes the
large-prime argument in degree 104.

\paragraph{An independent check on the adjoint branch.}
The weight-53 cusp space of level 3 and character \(\chi_{-3}\) gives
a separate check of the two first-field trace targets for adjoint systems.
Write \(a_q\) for the eigenvalue of \(T_q\) and \(\Delta_q\) for the trace
of the trace-zero adjoint representation at the tested place minus
\(1+Q^{52}+Q^{-52}\). The residue norms at \(q=2,7\) are \(Q=4,7\),
respectively. At the inert prime the Frobenius over \(E_3\) is the square
of the rational Frobenius. Thus \(\tr\operatorname{Ad}^0(g)=(\tr g)^2/\det g-1\)
gives
\[
\begin{aligned}
 2^{104}\Delta_2&=(a_2^2+2^{53})^2-(1+2^{104})^2,\\
 7^{52}\Delta_7&=a_7^2-(1+7^{52})^2 .
\end{aligned}
\]
The \href{https://github.com/leopintar05/hecke-k-theory-104/blob/v5/check_adjoint104.py}{adjoint verifier}
constructs both \(16\times16\) matrices from Fourier expansions. The gcd
of the determinants of the displayed polynomials in those matrices is
\(3^{76}5^{12}11^2 19^2(p_1p_2p_3)^2\).

\newpage
\section{The other 25 degrees and the small primes}
\label{sec:lower}
For each even \(2\le e\le50\), the odd part of
\(\gcd(A_3(e),A_7(e))\) equals 1 except at \(e=12,18,36,42\),
where it equals \(47,37,37^2,43^2\), respectively. All relevant
Bernoulli denominators are smaller than \(2^{31}\). Hence, at every large
prime \(\ell\), the three unit conditions hold over \(E_3\) if
\(\ell\nmid A_3(e)\), and over \(E_7\) if \(\ell\mid A_3(e)\).

Write \(C_q,U_q\) for the archived shifted classical and full compact
determinants in the first field at the probe \(q=2,7\), and put
\(G_e=\gcd(C_2U_2,C_7U_7)\). With
\(b_j=|\num(B_{j,\eta_3}/j)|\), the recorded integers satisfy
\[
 v_\ell(G_e)=v_\ell(b_{e+1})+3v_\ell(b_{2e+1})\qquad(\ell>337).
\]
For each of the 25 exponents the certificate expresses the reduced numerator
and denominator of \(G_e/(b_{e+1}b_{2e+1}^3)\) as products of factors
at most 337. This proves the displayed finite identity.
At a large \(\ell\nmid A_3(e)\), a witness would force
\(\ell\mid U_2\) and \(\ell\mid U_7\), hence \(\ell\mid G_e\).
The identity rules this out. The following table accounts for the
large divisors of \(A_3(e)\) that are left.

\begin{center}
\small
\begin{tabular}{@{}l p{0.64\linewidth}@{}}\toprule
Degree \(2e\) & Exclusion of remaining large primes \\ \midrule
4, 8, 12, 16, 24, 28 & \(A_3(e)\) has no prime divisor at or above \(2^{31}\).\\
20, 36 & One cyclotomic exclusion in each degree.\\
32, 40 & One directed \(E_7\) test in each degree, and one further cyclotomic exclusion in degree 40.\\
44, 48 & Directed \(E_7\) tests at two primes and one prime, respectively.\\
52, 56, 60, 64, 68 & Directed \(E_7\) tests at \(4,2,4,4,3\) primes, respectively.\\
72 & A rank-1,944 directed test modulo a product containing all large divisors.\\
76, 80, 84, 88, 92, 96, 100 & One signed \(E_7\) test per degree, of ranks 1,140, 1,330, 1,540, 1,771, 2,024, 2,300 and 2,600, respectively.\\ \bottomrule
\end{tabular}
\end{center}

In a cyclotomic row put \(j=\ell-1-e\). The group in
\cite[Thm.~5.1]{jkpsz} is the even \(\omega^j\)-component modulo
\(\ell\) of the cyclotomic class group. For these primes
\(2\le j\le\ell-3\). The reflection inequality bounds its dimension by
that of the \(\omega^{1-j}\)-component. Herbrand's theorem makes the latter
zero if \(B_j\not\equiv0\pmod\ell\). These are ordinary Bernoulli numbers.
For instance, in degree 20 the remaining prime is \(9\,496\,386\,083\)
and the residue is \(3\,753\,150\,554\).
The other two nonzero residues appear in the same
\href{https://github.com/leopintar05/hecke-k-theory-104/releases/tag/v1.1}{certificate archive}.
For the cyclotomic criterion see also \cite[\S1]{ribet}.

A directed test uses one of the two places above 2 in \(E_7\) and the
target \(u_2=2^{2e}+2^e+1\). The block elimination uses this target
in place of the doubled target for the sum of directions. The
certificates check it is a unit. For the prime-by-prime tests the
norm of the determinant, or the product from its two coefficient embeddings,
is a unit modulo the tested prime. At degree 72 the calculation verifies
right inverses for both the evaluation and numerator matrices modulo the
recorded modulus. These identities persist modulo every prime divisor.
In the final seven degrees the archived modulus \(M_e\) is obtained from
\(A_3(e)\) by removing specified factors below \(2^{31}\). The signed
calculation gives \(\gcd(2u_2,M_e)=\gcd(\det W_e,M_e)=1\) in every row.
Thus every possible large prime is excluded.

For odd \(\ell<2^{31}\) the character \(\omega^{-e}\) is even.
The Kummer--Vandiver computation of Hart, Harvey and Ong~\cite{hho}
gives trivial \(\ell\)-part in the plus class group throughout this range,
so \cite[Thm.~5.1]{jkpsz} gives \(K_{2e}(\Z)/\ell=0\).
Weibel's table gives trivial 2-primary part in positive degrees divisible
by four~\cite[VI, Cor.~9.8]{weibel}. Since these groups are finite,
the exclusion of every prime proves the theorem, including degree 104.

\newpage
\section{Independent checks and reproducibility}
\paragraph{Two further cyclotomic checks in degree 104.}
In Section~\ref{sec:degree104}, the two ordinary Bernoulli residues at
\(p_1,p_2\) give separate exclusions by reflection and Herbrand's theorem.
Here is the reflection argument for the even index \(j=p-53\). Let \(A\) be the class group of \(\Q(\zeta_p)\) modulo \(p\).
The Kummer radical of its maximal unramified elementary abelian \(p\)-extension
is dual to \(A\) with values in \(\mu_p\). Its \(\omega^{1-j}\)-part has
dimension \(\dim A_{j}\) and lies in the classes of elements whose finite
valuations are divisible by \(p\). Modulo units these classes inject into
the \(p\)-torsion of the class group, via \((a)=\mathfrak a^p\mapsto[\mathfrak a]\).
The only odd character in the units modulo \(p\) is \(\omega\), from roots
of unity. For the nontrivial even \(j\) here the \(\omega^{1-j}\)-unit part
vanishes. This proves \(\dim A_j\leq\dim A_{1-j}\), since the \(p\)-torsion
and the quotient modulo \(p\) have the same dimension in each character.

The release's \texttt{check\_reflection104.py} computes these residues with
FLINT and checks its evaluation against exact rational Bernoulli numbers
at two small primes.

\paragraph{Verifying the computation.}
In the release, \texttt{python3 check\_step17\_coverage.py} recomputes the
Bernoulli quantities, checks the 25 support identities and tests the
exclusions against the stored records. For degrees through 72 it removes
from \(A_3(e)\) the prime powers covered by the recorded tests and verifies
that only small factors remain. The nested through-40, through-48 and
through-72 archives supply the original calculations.
\texttt{check\_through100.py} also checks the products of the recorded
determinant blocks in the seven signed rows.
For degree 104 the separate reconstruction program \texttt{reproduce.py}
regenerates the matrices. The archived replay reproduced both rank-324
matrices and all four rank-2,925 residues, and a second evaluator checked
three complete rows (8,775 entries).
The \href{https://github.com/leopintar05/hecke-k-theory-104/blob/v5/REPRODUCE.md}{reproduction instructions}
give the commands for each type of check.

\noindent The \href{https://github.com/leopintar05/hecke-k-theory-104/releases/tag/v5}{versioned release} contains the manuscript, TeX source, arithmetic verifiers and certificate bundle.

{\small\textit{Contributions.} Leo Pintar initiated and led this investigation into the \(K\)-theoretic consequences of Alpöge’s Step 17. OpenAI Codex contributed to the mathematical arguments, wrote and ran the verification code, and drafted the manuscript.}

\begingroup\small
\renewcommand{\refname}{References}

\endgroup
\end{document}